\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.01in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem*{internaltheorem}{Theorem A}
\newtheorem*{walktheorem}{Theorem B}
\newtheorem*{periodtheorem}{Theorem C}
\newtheorem*{liftsthm}{Simultaneous lifting theorem}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}

\newcommand{\cL}{\mathcal L}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rank}

\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\supp}{supp}

\begin{document}
\title[Iterated differences and Gaussian approximation]{Large Convex Progressions in Iterated Difference Sets and Gaussian Approximation}
\date{Preprint, 28 December 2026}

\begin{abstract}
Let \(A\) be a finite nonempty subset of an abelian group and
put \(D=1+\log(|A+A|/|A|)\). For every \(\epsilon>0\), a sum of
\(O_\epsilon(D^{1+\epsilon})\) copies of \(A-A\) contains a symmetric
convex coset progression of rank \(O(D)\) and size between
\(|A|e^{-O_\epsilon(D)}\) and \(|A|\), proper on its double.
The bounds are uniform in the exponent of the group.
We also construct a single step law on \(A\) with maximum atom at
most \(e^{O_\epsilon(D)}/|A|\). For every \(t\ge C_\epsilon D^{1+\epsilon}\),
the difference of two independent \(t\)-step walks has relative
entropy \(O_\epsilon(D)\) with respect to the image of a lattice
Gaussian with independent uniform subgroup noise. The collision
probability agrees with the mass of this reference law at zero
up to a factor \(e^{O_\epsilon(D)}\). We identify the contribution
of the kernel of the lattice map to this mass.
Both results use simultaneous lifts of concentrated
characters. For a fixed penalty, the same construction can give
arbitrarily large relative entropy at time one compared with \(D\).
We exhibit this obstruction on words with prescribed letter counts
and recover the time-one bound by fixing the positions and values
of the letters outside a central interval before selecting the law.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}
\section*{Introduction}
How many copies of \(A-A\) suffice to contain a large progression?
The proof uses the probability of reaching a given point by an
ordered sum of differences. It gives a second result about the
distribution of that sum. Several lattice sites can represent
the same point of the original group, and their combined weight
determines the collision probability there.

Let \(A\) be a finite nonempty subset of an abelian group \(G\).
Write \(n=|A|\), \(K=|A+A|/n\), \(D=1+\log K\) and \(L=\log(2+D)\).
All logarithms are natural unless a base is indicated.
A symmetric convex coset progression is an image
\(H_0+\phi(C\cap\Lambda)\), where \(H_0\le G\) is finite,
\(\phi:\Lambda\to G\) is a homomorphism from a rank-\(r\) lattice
and \(C=-C\) is a compact convex body in its real span.
Its rank is \(r\), and its parameter count at dilation \(s\) is
\(|H_0|\,|sC\cap\Lambda|\). We call it \(s\)-proper if
\((h,z)\mapsto h+\phi(z)\) is injective on
\(H_0\times(sC\cap\Lambda)\).

\begin{internaltheorem}
Fix \(\epsilon>0\) and an integer \(s\ge1\). There is an integer \(m=O_\epsilon(D^{1+\epsilon})\) such that \(m(A-A)\) contains an \(s\)-proper symmetric convex coset progression \(P\) with
\[
 \rk P=O(D),\qquad ne^{-O_{\epsilon,s}(D)}\le |P|\le n .
\]
The same difference set also contains an \(s\)-proper progression of rank \(O(D)\) whose \(\exp(O_{\epsilon,s}(D))\) translates cover \(A\), with no upper size requirement on this second progression.
\end{internaltheorem}
The two progressions can differ. The first has a size bound, while
the second has a covering bound.

For the random walk, write \(S_t\) for the sum of \(t\)
independent steps and \(S_t'\) for an independent copy. Let
\(R_t\) be the law of \(S_t-S_t'\). The reference law \(Q_t\)
is obtained by choosing \(z\) in a lattice \(\Lambda\) with
weights \(e^{-\|z\|^2/t}\), applying a homomorphism
\(\phi:\Lambda\to G\), and adding independent uniform noise on
a finite subgroup \(H_0\). Put
\[
 \Gamma=\ker(\Lambda\to G/H_0),\qquad
 \Theta_B(t)=\sum_{z\in B}e^{-\|z\|^2/t},\qquad
 V(t)=|H_0|\frac{\Theta_\Lambda(t)}{\Theta_\Gamma(t)}.
\]
\begin{walktheorem}
For every \(\epsilon>0\) there is one law on \(A\) of maximum
atom at most \(e^{O_\epsilon(D)}/n\), and one choice of
\(\Lambda,\phi,H_0\) with \(r=\rk\Lambda=O(D)\), such that
for every integer \(t\ge C_\epsilon D^{1+\epsilon}\),
\[
 D_{\rm KL}(R_t\Vert Q_t)\le C_\epsilon D,\qquad
 \left|\log\big(V(t)\Pr(S_t=S_t')\big)\right|\le C_\epsilon D .
\]
The same reference at time one satisfies
\[
 \begin{split}
 D_{\rm KL}(R_1\Vert Q_1)
 &=\log(V(1)/n)+O_\epsilon(D)\\
 &=-\log\big(n\Pr(S_t=S_t')\big)-\tfrac r2\log t\\
 &\hspace{12mm}+\log\!\big(\Theta_\Gamma(t)/\Theta_\Gamma(1)\big)
            +O_\epsilon(D).
 \end{split}
\]
\end{walktheorem}
For an injective evaluation modulo \(H_0\) the last logarithm
vanishes. In a finite group the kernel has full rank, and this
term eventually cancels the growth \((r/2)\log t\) up to an
additive constant depending on the lattice. Section~\ref{sec:physical}
shows that \(D_{\rm KL}(R_1\Vert Q_1)=O(D)\) would suffice for
a polynomial covering bound with doubled parameter count at most \(n\).

How much can the relative entropy change between time one and
the times in Theorem B? The subgroup \(H_0\) gives a lower bound
which holds at every temperature,
\[
 D_{\rm KL}(R_t\Vert Q_t)\ge \log|H_0|-H(R_t).
\]
Our construction selects the step law by minimizing a penalized
entropy and takes \(H_0\) to be the image of the torsion in a
group of mixed difference relations. Even when the input has a
polynomial cover by cubes, this subgroup can be too large for
the time-one bound.

\begin{periodtheorem}
Fix a sufficiently small constant penalty \(\eta>0\) in
Sections 1--4. For each sufficiently large prime \(p\) and
all sufficiently large even \(m\) there is a set
\(A\subset\F_p^m\) with
\[
 D\asymp_\eta m,\qquad
 \log n=\tfrac m2\log p+O_\eta(m).
\]
Every choice in that construction gives
\(\dim H_0=m-o(m)\). In particular
\[
 D_{\rm KL}(R_t\Vert Q_t)
 \ge \tfrac m2\log(p/t)-O_\eta(m)-o(m)\log p
 \qquad(t\ge1).
\]
Here \(m\) tends to infinity at fixed \(p,\eta\).
There is a subset \(A'\subset A\) with
\(\log(n/|A'|)=O_\eta(m(\log p)/p)\) for which every choice
in the same construction on \(A'\) gives \(H'_0=0\) and
\(D_{\rm KL}(R'_1\Vert Q'_1)=O_\eta(D)\).
\end{periodtheorem}

Thus \(D_{\rm KL}(R_1\Vert Q_1)/D\) is unbounded as we
subsequently let \(p\) grow. Section~\ref{sec:period} proves
the lower bound for all pairs within \(o(m)\) of the minimum
in Section 1 and all labellings that evaluate to the two
inputs up to translation and preserve their mixed differences. The
coordinate restriction there changes the minimum by at most
\(O_\eta(m(\log p)/p)\), which can be linear in \(m\) at a
fixed prime.

For \(K=1\), \(A\) is a coset of \(A-A\). Indeed all the
translates \(a+A\), \(a\in A\), coincide with \(A+A\), so
every difference stabilizes \(A\). Take \(A-A\) for both
progressions, the uniform step on \(A\), \(H_0=A-A\) and
the zero lattice. Then \(R_t=Q_t\) for every \(t\).

The Bogolyubov--Ruzsa theorem of Sanders \cite{Sanders} finds a large progression inside \(2A-2A\) with polylogarithmic rank and quasipolynomial size bounds. For density \(\alpha\) in a finite abelian group, put
\(u=\log(2/\alpha)\). Fei \cite[Corollary 1.9]{Fei} finds a
Bohr set of rank \(O(u^3)\) and radius \(\gg u^{-3}\) in
\(2A-2A\), giving codimension \(O(u^3)\) over \(\F_2\).
At depth \(O(u)\), Raghavan's global weak Bogolyubov lemma
\cite[Appendix B]{Rag} gives rank \(O(u)\) and radius
\(\gg 1/u\). The usual volume estimate at these parameters
gives relative size \(\exp(-O(u\log(2u)))\).
For small doubling in binary vector spaces, Gowers, Green,
Manners and Tao \cite[Remark 2.4]{GGMT} sketch a subspace
of size \(K^{-O(1)}|A|\) at polylogarithmic depth.
Their bounded-torsion theorem \cite[Theorem 1.1]{BT}
gives polynomial covering by a subgroup inside a polylogarithmic
number of differences for each fixed exponent.

In fact for fixed exponent \(h\ge2\) logarithmic depth already
follows by combining these results. The covering theorem gives
a subgroup \(J\) of size at most \(n\) and a translate of \(J\)
meeting \(A\) in \(ne^{-O_h(D)}\) or more points. Translate this
intersection into \(J\) and apply the global weak lemma. The
resulting Bohr set contains the common kernel of \(O_h(D)\)
characters, of index at most \(h^{O_h(D)}\) in \(J\). This
subgroup has the required lower size and lies in \(O_h(D)\)
differences. It also covers \(A\) with \(e^{O_h(D)}\) translates
by subdividing the original covering. Thus the issue here is
uniformity in the exponent, including groups of infinite exponent.

We use the entropic Ruzsa calculus \cite{Tao,GMT}, binary entropic polynomial Freiman--Ruzsa \cite{GGMT}, and the penalized entropy iteration of Raghavan \cite{Rag}. Raghavan's general covering theorem allows a logarithmic cost of order \(D\log(2D)\). We seek polynomial cardinality in an iterated difference set. The proof first modifies the set of available generators while retaining its actual mixed difference relations. A failure to lift a concentrated character then increases a bounded integer, the free rank. The second minimization below makes the losses in that iteration summable within the desired budget.

\subsection*{Simultaneous lifting}
For random variables \(X,Y\), write \(H(X)\) for Shannon entropy in nats and \(d(X,Y)=H(X-Y)-(H(X)+H(Y))/2\), using independent copies. A character is written additively with values in \(\T=\R/\Z\). In a Euclidean space we identify linear functionals with vectors and use the dual lattice \(\Lambda^*=\{\xi:\langle\xi,\Lambda\rangle\subseteq\Z\}\).
\begin{liftsthm}
There exists a sufficiently small absolute \(\eta_0>0\). Fix \(\eta_0/L\le\eta\le\eta_0\). There are two independent laws \(X,Y\) on original sites, labelled in one finitely generated group
\(H=T\oplus\Lambda\) with \(T\) finite and \(\Lambda\) a lattice of rank \(r\le C D\). Each colour is anchored separately. There is a homomorphism back to the original group giving exactly the anchored original labels. All actual mixed difference equalities hold in this model and conversely. The variables \(X,Y\) below denote the anchored labels. The two supports together generate \(H\) by their within-colour differences. The maximum atom of either law is at most \(e^{CD/\eta}/n\), and their mixed entropic Ruzsa distance is \(O(D)\).

Use free coordinates in which the sum of the two centered covariance matrices is the identity. Write \(\widehat X(\chi)=\mathbb E e^{2\pi i\chi(X)}\), where phases are in turns, and put
\[
 u(\chi)=|\widehat X(\chi)|^2,\quad
 a=(1+6\eta)/2,\quad p=1+\log 2/\log(1/a) .
\]
Put \(b=p/(p-1)=1+\log_2(1/a)\). Then for an absolute \(c>0\), simultaneously for \emph{every} character of \(H\),
\begin{equation}
 1-u(\chi)\le s_*:=c L^{-2/b}
 \quad\Longrightarrow\quad
 \chi|_T=0,\qquad
 \min_{\xi\bmod\Lambda^*=\chi|_\Lambda}\|\xi\|^2
                  \le C(1-u(\chi)). \tag{1}
\end{equation}
The same conclusion holds for \(Y\). One may replace \(a\) throughout by any larger fixed number below \(0.6\). With the displayed choice of \(a\) and \(\eta=\eta_0/L\), one has \(2/b=1+O(1/L)\), so \(s_*\gg 1/L\). The lifts in (1) are genuine real homomorphisms on the same presentation. This includes characters that need not come from the physical group.

Define
\[
 N(t)=|T|\sum_{z\in\Lambda}\exp(-\|z\|^2/t),\qquad
 q_t=\Pr(X_1+\cdots+X_t=X'_1+\cdots+X'_t)
\]
using independent copies in \(H\). Then at every positive integer time
\begin{equation}
 \frac{e^{-Cr}}{N(t)}\ \le q_t\ \le\
 \frac{e^{Cr}}{N(t)}+\|X\|_\infty e^{-s_*(t-1)}. \tag{2}
\end{equation}
Here \(\|X\|_\infty\) denotes the largest atom. The finite subgroup and every lattice direction are counted only at their actual thermal widths. The estimate applies even when the lattice has thin directions.

\end{liftsthm}
Consequently, whenever \(q_t\ge 2\|X\|_\infty e^{-s_*(t-1)}\),
\begin{equation}
            \log\frac{N(1)}{n}
       =-\log(nq_t)-\log\frac{N(t)}{N(1)}+O(D). \tag{3}
\end{equation}
The expansion subtracted here belongs to the \emph{same chosen lattice}.
Section 6 gives sufficient times for (3). For fixed \(\eta\)
an upper bound \(O(D)\) on the right would suffice for a
polynomial cover. On the examples in Theorem C we have
\(N(1)\ge V(1)\ge |H_0|\), so both \(\log(N(1)/n)\)
and \(\log(V(1)/n)\) can exceed any fixed multiple of \(D\).
\section{Two minimizations and the cost of deleting vertices}
For probability laws on \(A\), taking the two variables independently, minimize
\[
 F(P,Q)=H(P-Q)-a_0(H(P)+H(Q)),\qquad a_0=(1+\eta)/2.
\]
Use \(P,Q\) for a minimizing pair. Compactness gives existence. Comparison to two independent uniforms and \(|A-A|\le e^{2D}n\) gives
\[
 d(P,Q)+\tfrac\eta2(2\log n-H(P)-H(Q))\le 2D.
\]
Write \(D_{\rm KL}\) for relative entropy. The difference-set bound follows from the Ruzsa triangle inequality. Restrict all future variations to the positive supports of the pair. For a variation of one marginal, first variation and the entropy chain rule give exactly
\begin{equation}
 F(P',Q')-F(P,Q)
 =a_0\{D_{\rm KL}(P'\Vert P)+D_{\rm KL}(Q'\Vert Q)\}
                  -D_{\rm KL}(P'-Q'\Vert P-Q). \tag{4}
\end{equation}
In this notation differences mean convolution with the reflected independent law. Expand each entropy by cross entropy. The linear terms vanish by stationarity. When both marginals move the formula adds
\begin{equation}
       \sum_{x,y}(P'-P)(x)(Q'-Q)(y)[-\log (P-Q)(x-y)] \tag{5}
\end{equation}
to its right side. We give a separate bound for simultaneous deletion below.

Write \(B(u,v)\) for (5) with signed mass-zero variations \(u,v\). The second variation at the minimum gives
\begin{equation}
 |B(u,v)|\le a_0\|u/P\|_{L^2(P)}\|v/Q\|_{L^2(Q)}. \tag{6}
\end{equation}
Indeed along the two perturbations \(P+t u,Q\pm t v\) the quadratic coefficient is
\(a_0(\|u/P\|_2^2+\|v/Q\|_2^2)/2\pm B(u,v)\) minus a nonnegative output Fisher term. Use both signs and rescale the two variations reciprocally. Atoms outside the original sum support never enter these perturbations.

For \emph{any} surviving sets \(S_P,S_Q\) each omitting probability at most \(\delta=c_1(2+D)^{-10}\), the two conditional laws have chi-squared errors at most \(\delta/(1-\delta)\). By (4)--(6) their objective increases by at most \(C\delta\). On the two surviving sets minimize anew
\begin{equation}
         F(R,S)+\eta[D_{\rm KL}(R\Vert P)+D_{\rm KL}(S\Vert Q)] . \tag{7}
\end{equation}
Call a minimizing pair \(R,S\). The original minimum is a lower bound for \(F(R,S)\), so
\begin{equation}
 D_{\rm KL}(R\Vert P)+D_{\rm KL}(S\Vert Q)\le C\delta/\eta,\qquad
 d(R,S)\le 2D+C\delta . \tag{8}
\end{equation}
In particular the total variation errors are \(O(\sqrt{\delta/\eta})\). These errors are always relative to the \emph{first} optimizer. The successive choices of survivor sets will not add their total variation errors.

Both objectives have the form \(H(R-S)-a'(H(R)+H(S))\) plus linear terms, with \(a'\le a\). First variation in one marginal gives the following inequality for every alternative \(R'\) on its positive support.
\begin{equation}
      D_{\rm KL}(R'-S\Vert R-S)\le a'D_{\rm KL}(R'\Vert R). \tag{9}
\end{equation}
The other colour obeys the same bound. In fact for a one-sided change the difference of the penalized objectives is exactly \(a^\prime D_{\rm KL}(R^\prime\Vert R)-D_{\rm KL}(R^\prime-S\Vert R-S)\), since the extra linear terms cancel the first variation. This difference is nonnegative by minimality. The reoptimized coefficient is \(a_0+\eta=(1+3\eta)/2\), so the larger \(a\) is admissible in both cases. For the original pair, stationarity gives
\[
  \mathbb E_Q[-\log(P-Q)(x-Y)]
       = H(P-Q)+a_0(\log(1/P(x))-H(P))\ \ge H(Q).
\]
Since \(H(P-Q)-H(Q)\le2d(P,Q)\) this gives \(\|P\|_\infty,\|Q\|_\infty\le e^{CD/\eta}/n\). For (7) the left side with \(R,S\) equals
\[
 H(R-S)+(a_0+\eta)(\log(1/R(x))-H(R))
       -\eta(\log(1/P(x))-\mathbb E_R\log(1/P)).
\]
The same lower bound \(H(S)\), (8), and the original atom cap give \(\|R\|_\infty,\|S\|_\infty\le e^{CD/\eta}/n\). Here \(\mathbb E_R\log(1/P)=H(R)+D_{\rm KL}(R\Vert P)\le\log n+C\delta/\eta\) and \(H(R),H(S)\ge\log n-O(D/\eta)\) by the objective comparison. More explicitly, \(F(R,S)\le 2D-\eta\log n+C\delta\) while \(F(R,S)\ge-\eta(H(R)+H(S))/2\). These inequalities give the asserted entropy lower bounds.

\section{Rank and concentration of quotient readings}
We use the triangle inequality for \(d\) \cite[Section 2]{Tao} and
its contraction under homomorphisms \cite{GMT}. We will also use
the following estimate for independent copies \(Z,Z_1,Z_2\):
\[
 \begin{aligned}
 H(Z+Z_1)&\le H(Z+Z_1-Z_2)\\
 &\le H(Z-Z_2)+H(Z_1-Z_2)-H(Z_2)
 =H(Z)+2d(Z,Z).
 \end{aligned}
\]
The first inequality follows by conditioning on \(Z_2\).
For the second, adding the independent \(Z_1\) to \(Z-Z_2\)
can only decrease its mutual information with \(Z\).

When passing to the group with two sets of generators, pin one generator in each set and impose equality of the formal differences whenever the corresponding differences in \(A\) agree. Evaluation sends each generator to its original vertex minus the anchor of its own set. Thus the representation does not change the entropy of either operand or of the mixed difference.

Call a pair of maps \(f,g\) compatible if \(f(x)-g(y)\) is determined by the actual difference \(x-y\). The codomain can be any abelian group. Write \(U=f(R),V=g(S)\). Conditioning the two operands on their readings reduces the output entropy by at least \(H(U-V)\), while the linear terms in the objective average unchanged. Thus
\begin{equation}
                      H(U-V)\le a'(H(U)+H(V)). \tag{10}
\end{equation}
It holds also for every quotient of the readings.

\emph{No rare exact quotient.} There is an absolute \(\zeta>0\) such that if \(U,V\) each put mass at least \(1-\zeta\) on a point, both are constant. Translate their modes to zero and let the off-mode masses be \(p_1,p_2\). Given the difference and the indicator that both operands are nonzero, the residual uncertainty when exactly one operand is nonzero is at most \((p_1+p_2)\log2\) in the average. On the event that both values are nonzero use independence before observing the difference. Thus
\[
 H(U,V\mid U-V)\le h_2(p_1p_2)+(p_1+p_2)\log2+
                       p_2 H(U)+p_1 H(V),
\]
where \(h_2\) is binary entropy in nats. The right side is \(o(H(U)+H(V))\) uniformly as both probabilities tend to zero. This contradicts (10) unless both are constant.

\emph{Rank.} The group generated by two anchored supports subject to all actual mixed-difference relations has free rank \(O(D)\) for either optimizer. The linear terms in (7) cancel in (10), so the same argument applies to both minimizers. Project the anchored labels to the free quotient and write \(Z,Z'\) for the resulting variables. Since passing to the anchored labels preserves the mixed distance, entropic fibring \cite[Section 4]{GMT} gives \(d(Z,Z')\le d(R,S)\). Hence each self-distance is at most \(2d(R,S)\) by the triangle inequality. For an independent copy \(Z_1\) of \(Z\) the two values \(Z+Z_1,Z-Z_1\) determine both operands and have the same parity. Hence
\[
 H(Z\bmod2)\le I(Z+Z_1;Z-Z_1)\le3d(Z,Z),
\]
by the independent-copy estimate above. The common parity has
entropy at least \(H(Z\bmod 2)\) by conditioning on the second
summand. The same holds for \(Z'\).

In their common binary quotient let \(E\) denote the mean input
entropy and \(d_0\) the distance. Binary entropic PFR
\cite[Theorem 1.8]{GGMT} gives a subgroup \(J\) with sum of
distances to its uniform law at most \(C_2d_0\), with \(C_2=11\).
For any reading \(U\) and independent uniform \(U_J\) on \(J\),
\(H(U-U_J)=H(U\bmod J)+\log|J|\). Thus, writing \(E'\) for
the mean entropy after quotienting by \(J\), we have
\[
 2E'+\log|J|-E\le C_2d_0,\qquad E-E'\le\log|J|.
\]
It follows from (10) that
\(E'\le C_2d_0\le C_2(2a'-1)E\le 6C_2\eta_0 E\).
Choose \(\eta_0\) so \(6C_2\eta_0<1/2\) and repeat on the quotient.
Whenever \(E>0\), we have \(E'\le E/2\), so \(J\) is nontrivial
and the dimension drops. Also \(\log|J|\le (1+6C_2\eta_0)E\).
Iteration ends with both readings constant. Their support differences
generate the whole binary space, so the orders multiply to
\(2^{\mathrm{rank}}\). Summing the geometric series proves the bound.

\section{Tail estimates on the real line and the circle}
For any compatible scalar maps in the real line or circle, choose a centre separately in each colour. Write \(U,V\) here for the nonnegative distances to those centres and \(Z\) for the distance of the output reading to the difference of the centres. Thus \(|U-V|\le Z\le U+V\). If the two means are at most \(w\), then
\begin{equation}
        \Pr(U>Rw)+\Pr(V>Rw)\le C\exp(-cR^b)\qquad(R\ge1). \tag{11}
\end{equation}
The zero-mean case is immediate. Rescale to \(w=1\). From (9), the variational formula for relative entropy, and \(Z\ge U-V\), for \(\lambda>0\)
\[
      a\log\mathbb E e^{\lambda U/a}
         \le\lambda+\log\mathbb E e^{\lambda Z}
         \le\lambda+\log\mathbb E e^{\lambda U}+\log\mathbb E e^{\lambda V}.
\]
Indeed an alternative first marginal \(R^\prime\) gives \(\log\E e^{\lambda Z}\ge\lambda(\E_{R^\prime}U-1)-aD_{\rm KL}(R^\prime\Vert R)\). Take the supremum over \(R^\prime\) to obtain the first inequality. Independence gives the second. Reverse the roles as well.

To initialize at an absolute radius, let \(p(t)=\max(\Pr(U>t),\Pr(V>t))\). Condition the larger tail operand on being \(>t\). The other is \(\le 10\) with probability at least \(0.9\), whereas the old output exceeds \(t-10\) with probability at most \(2p((t-10)/2)\). By (9) and the elementary binary KL bound,
\[
                 p(2s+10)\le C p(s)^{0.9/a}.
\]
For an exponential starting bound use the whole convolution in the preceding binary test. Put \(p_j=p(jM)\) for \(j\ge1\), \(p_0=1\), with \(M>10\) a large absolute constant. If \(U+V>jM-10\), the nonnegative integers \(\max(0,\lceil U/M\rceil-1)\) and its counterpart for \(V\) sum to at least \(j-2\). Thus by independence
\[
 p_j\le C\left(\sum_{i=0}^{j-2}p_i p_{j-2-i}\right)^{0.9/a}
 \qquad (j\ge3).
\]
Inductively \(p_j\le e^{-j}\). The right hand side is at most \(C((j-1)e^{-j+2})^{0.9/a}\le e^{-j}\) beyond an absolute index, and Markov handles the finite initial range by increasing \(M\).

Consequently \(M_0(\lambda)=\max(\log\mathbb E e^{\lambda U},\log\mathbb E e^{\lambda V})\) is bounded at a fixed positive \(\lambda_0\). Iterate \(M_0(\lambda/a)\le(2M_0(\lambda)+\lambda)/a\). Since \((1/a)^p=2/a\), the added terms form a summable geometric series after normalizing by \(\lambda^p\). Monotonicity gives \(M_0(\lambda)\le C\lambda^p\) for \(\lambda\ge\lambda_0\). Chernoff optimization proves (11).

Two consequences will be used. First, if the two real readings lie within \(w\) of their respective centres except on sets of probability at most a sufficiently small absolute constant, both second moments about those centres are \(O(w^2)\). Indeed (11) gives second moments at most \(C\) times the square of the larger mean. Split that mean at \(w\) and absorb the exceptional term by Cauchy--Schwarz. This works also at \(w=0\).

Second, if a circle character on a group containing the actual two laws has \(1-|\widehat R(\chi)|^2=s\), then \(1-|\widehat S(\chi)|^2\le C s\). To see this, linearize (9) in the second colour at its own law. For every centred score \(g\) this gives
\[
             \|\mathbb E[g(Y)\mid X-Y]\|_2^2\le a\|g(Y)\|_2^2
\]
by second variation, with \(X\sim R,Y\sim S\). Complex scores follow by real and imaginary parts. The conjugated phase of \(Y\) times the mean phase of \(X\) predicts the output phase with mean-square error \(s\). Equivalently, the variance of the conditional mean of the output phase given \(Y\) is \((1-s)(1-|\widehat S(\chi)|^2)\). By adjoint contraction this is at most \(a\) times the total output variance \(s+(1-s)(1-|\widehat S(\chi)|^2)\). This proves the claim. For small \(s\) both mean phases are nonzero. The circular distances to their arguments have means \(O(\sqrt s)\) by the elementary chord inequality. The same proof applies with the colours exchanged.

\section{Selecting one presentation for all characters}
For any two surviving subsets \(U,V\) of the first minimizer supports with erased probabilities at most \(\delta\), let \(E(U,V)\) be the free abelian group on their two sets of generators, anchored separately, modulo \emph{all} equalities
\[
             [x]-[y]=[x']-[y']\qquad (x-y=x'-y').
\]
Here and below brackets distinguish the two colours. The resulting quotient can have torsion. Its physical evaluation is genuine. For each such choice take the auxiliary minimizer \(R,S\) of (7). In \(E(U,V)\) form the subgroup \(H(U,V)\) generated by within-colour differences on \(\operatorname{supp}R,\operatorname{supp}S\). Its rank is at most \(C_0D\) by Section 2 because it is a quotient of the presentation on the smaller supports.

There is an invariance that is useful before optimizing rank. Suppose a second such choice has supports from another auxiliary minimizer. The intersections of the two first-colour supports and of the two second-colour supports each have probability \(1-O(\sqrt{\delta/\eta})\) under their respective laws, by (8). Within either presentation, the differences on the two intersections already generate its entire \(H\). Indeed quotient \(H\) by their span, anchoring each colour at an intersection point. The two images then have atoms exceeding \(1-\zeta\). The readings are compatible, so Section 2 makes both images constant. This is an integral generation statement, including the torsion.

Start with no deletions. At each stage use the following test on the current laws \(R,S\) and current \(H\). For any character \(\chi\) having \(s=1-|\widehat R(\chi)|^2\le s_*\) or the corresponding bound for \(S\), consider the conclusion of (1) with its scale \(s\). Use intrinsic covariance here, so the claimed norm squared is the sum of variances of the real lift. If it fails, extend this character to \(E(U,V)\), which is possible by divisibility of the circle (or by adjoining generators and choosing roots). Take its two readings on \(U,V\), with the corresponding anchor shifts.

They define compatible circle readings also on the currently surviving portion of the \emph{first} optimizer. To apply (11) we use the auxiliary minimizer on those sets and then transfer the resulting estimate to the first minimizer. The following detail is essential, since these readings need not be defined on the erased sites.

\subsection{The cost of the new cut}

For the extension of a failing character with \(s\le s_*\), inequality (11) on \(R,S\) gives probability \(O((2+D)^{-B})\) of being outside an arc of radius \(1/16\) about each mean argument, for an arbitrarily large fixed \(B\) by choosing \(c\) small. We use this estimate at the smaller radius \(1/64\) as well. Choose the constant so these probabilities are at most \(\delta^2\), using \((s_*)^{-b/2}\gg L\). Returning once to the first minimizer by (8) could charge the previous deletions again. We bound only the newly deleted mass by testing one event on the original difference distribution.

Call a site bad if erased previously or outside its \(1/64\)-arc. Under \(P,Q\) each bad probability is \(O(\delta/\eta)\). Indeed the squared Hellinger distance is bounded by the relative entropy in (8), and taking square roots of event masses is contractive for that distance.

Consider the subset of actual physical differences represented in \(U-V\) on which the circle difference is more than \(1/32\) from the difference of the chosen centres. It is well-defined by the relations in \(E(U,V)\), including on rows that also admit erased representations. Under \(P-Q\) its probability is \(O(\delta/\eta)\), since a pair of good endpoints cannot produce it. Now condition \(P\) on the \emph{new} erasure event consisting of sites still in \(U\) but outside their \(1/16\)-arc. If its mass is \(p_0>0\), the actual difference lands in the specified event with probability at least \(0.9\), since a good second endpoint suffices. Apply (9) to the original pair and take this binary output test. It gives
\begin{equation}
 a_0\log(1/p_0)\ge 0.9\log(\eta/(C\delta))-\log 2,\qquad
                   p_0\le C(\delta/\eta)^{3/2}. \tag{12}
\end{equation}
The same bound holds for the second colour. In particular with \(c_1\) small enough,
\((C_0D+2) C(\delta/\eta)^{3/2}\le\delta\). This estimate permits all proposed steps within the very same total erasure bound. It uses no extension of the phase to the missing vertices.

\subsection{Strict rank increase}

After the new cut, let \(U',V'\) be the remaining sets and recompute (7) relative to the first minimizer. There is a natural map of the new presentation to the preceding one on differences, using intersection anchors. More precisely, send each new generator to its old label minus the old label of a chosen common anchor of that colour. Every new mixed comparison is an old comparison, and the two anchor corrections cancel on taking differences of comparisons. By the intersection generation property the restriction sends \(H'\) onto \(H\), since the generators from the two intersections suffice on both sides. On \(U',V'\) the two centred principal phases lie in \([-1/16,1/16]\). Their mixed differences agree exactly on every physical difference row because their discrepancy is integral and has modulus at most \(1/4\). They give a genuine real homomorphism on the new presentation after anchoring.

If the rank did not increase, this homomorphism on \(H'\) would factor through its image in the old presentation, since the kernel would be torsion. Restrict its factor to the old \(H\). Modulo one it agrees with \(\chi\) on the two support intersections, hence on all of \(H\). Furthermore, on those intersections its values in each colour differ by a fixed additive constant from the centred principal phases. With probability at least \(1-\zeta'\) under each old law, these phases there have absolute value at most \(C_{\zeta'}\sqrt{s}\), by the circle estimate of Section 3, Markov and (8). Take \(\zeta'\) sufficiently small absolutely. Apply the real-reading consequence of (11) in the old law, centering at the two additive constants. Both variances of the lifted homomorphism are \(O(s)\). If \(s=0\) the character is already constant within each support and trivial on \(H\). This proves (1) with a fixed absolute constant whenever the rank does not increase, contradicting the choice of a failing character.

Thus each failure raises the rank by at least one, and (12) allows more steps than the rank bound permits. Stop at a passing presentation. Use its \(H\) and its auxiliary laws as \(X,Y\). This establishes the simultaneous assertion. The covariance normalization is legitimate because the within-colour differences generate \(H\).

\section{Counting lattice sites at each scale}
\begin{proof}[Completion of the simultaneous lifting theorem]
Use Haar probability on the dual of \(H\). The collision probability is \(\int u^t\). Off (1) its contribution is at most \(\|X\|_\infty e^{-s_*(t-1)}\) by Parseval. On (1) the character is trivial on \(T\), and \(u^t\le\exp(-c_2t\,\mathrm{dist}(\xi,\Lambda^*)^2)\). The Haar cost of the torsion restriction is exactly \(1/|T|\).

For a dual torus point choose a closest representative \(\xi\). Pairing opposite lattice shifts and using \(\cosh\ge1\) gives
\[
 e^{-c_2t\|\xi\|^2}\le
 \frac{\sum_{w\in\Lambda^*}e^{-c_2t\|\xi+w\|^2}}
      {\sum_{w\in\Lambda^*}e^{-c_2t\|w\|^2}} .
\]
By Poisson summation the Haar mean on the right is \(1/\sum_{z\in\Lambda}\exp(-\pi^2\|z\|^2/(c_2t))\). Changing the temperature by a fixed factor costs at most \(e^{Cr}\), by Poisson again and monotonicity of the dual sum. This proves the upper estimate including all coarse lattice directions.

For the lower estimate, the free projection of the \(t\)-sum has centered second moment at most \(rt\). At least half the probability lies in a ball of radius \(\sqrt{2rt}\) about its true mean. The shifted lattice Gaussian sum is bounded by the centered one by its nonnegative Fourier series. Thus at most \(e^{2r}N(t)\) sites are used in that ball including torsion. Cauchy--Schwarz proves the lower estimate with a factor \(1/4\) for \(r\ge1\). At rank zero use all \(|T|\) sites. This proves (2) and (3).\end{proof}

\subsection{From a large intersection to a cover}
At time one the ball used in the lower estimate contains at
least \(n e^{-CD/\eta}\) distinct original sites by the atom bound.
Recenter at an occupied site and double the radius. The resulting
body, including the torsion coordinate, has parameter count at
most \(e^{8r}N(1)\) by the same Gaussian comparison. Its evaluation
can identify different parameters.

Suppose \(\eta\) is fixed and \(N(1)\le ne^{O(D)}\).
Apply Lemma~\ref{cut} below with \(s=4\) to the image, using the
original sites in the translate as targets after translating back.
We obtain a \(4\)-proper progression of rank \(k=O(D)\) and size
at most \(ne^{O(D)}\), a translate of which contains at least
\(ne^{-O(D)}\) points of \(A\). We explain the size adjustment
for any such progression. Denote its period by \(J_0\), its
order by \(h=|J_0|\), its parameter body by \(C\) and its lattice
by \(M\). Write \(b(U)=|U\cap M|\). Properness gives
\(hb(C)\le ne^{O(D)}\).

If \(h\le n\), intersect \(C\) with growing centred ellipsoids
whose defining quadratic form separates the finitely many pairs
\(\{\pm z\}\) in \(C\cap M\). The count starts at one and
increases by two at each jump. Take the last intersection \(U\)
before exceeding \(n/h\), or \(C\) if it fits. Then
\[
 \tfrac13\min\{b(C),n/h\}\le b(U)\le n/h.
\]
Packing translates of \(U/16\) centred at lattice sites of \(U\)
and doubling the packing body gives \(b(U/8)\ge17^{-k}b(U)\).
Pack disjoint translates of \((U/8)\cap M\) with centres in
\(C\cap M\). They fit in \(2C\), so their number is at most
\[
 \frac{b(2C)}{b(U/8)}
 \le 5^k17^k\frac{b(C)}{b(U)}\le e^{O(D)}.
\]
Here packing translates of \(C/2\) inside \(2C+C/2\) gives
\(b(2C)\le5^k b(C)\). By maximality the translates of \(U/4\)
at the chosen centres cover the old sites. With period \(J_0\),
this smaller body is \(4\)-proper and has quadrupled parameter
count at most \(n\).

If \(h>n\), take consecutive subgroups \(J<J'\) of a composition
series of \(J_0\) with \(|J|\le n<|J'|\). Lift a generator of
\(J'/J\) and use the symmetric integer interval of radius
\(b=\lfloor(n/|J|-1)/8\rfloor\) in that direction over \(J\).
Since \(8b+1\le n/|J|<[J':J]\), this progression is \(4\)-proper
with quadrupled count at most \(n\). For \(b=0\) use \(J\) alone.
Consecutive intervals cover \(J'/J\) in \(O(|J'|/n)\) translates,
so \(O(h/n)\) translates cover \(J_0\). There are at most
\(ne^{O(D)}/h\) free sites to treat.

In either case some translate of the reduced progression contains
a set \(B\subseteq A\) of size \(ne^{-O(D)}\). Choose a maximal
disjoint family of translates of \(B\) by elements of \(A\).
There are at most \(|A+A|/|B|=e^{O(D)}\) centres, and their
translates of \(B-B\) cover \(A\). Doubling the reduced body
therefore gives a \(2\)-proper progression of rank \(O(D)\)
with doubled parameter count at most \(n\) whose translates
give the claimed cover.

\section{Entropy growth and the time of comparison}
Write \(S_j,T_j\) for the independent \(j\)-fold sums of \(X,Y\) \emph{in the selected group}, and \(d_j=d(S_j,T_j)\). Put \(G_j=(H(S_j)-H(X)+H(T_j)-H(Y))/2\) and \(\tau=3\eta\). The selected laws minimize (7) for all changes on their supports, including after passage to \(H\), since mixed differences are preserved in both directions. The added linear terms cancel on averaging conditional competitors. Consequently
\begin{equation}
          d_j\le d_1+\tau G_j,\qquad
          G_{2j}-G_j\le 6d_j. \tag{13}
\end{equation}
To check the first inequality, let \(j\ge2\) and put \(\mathcal S=S_j,\ \mathcal T=T_j\). Write \(d_{\rm cond}\) for the average distance of \(X_j\mid\mathcal S\) and \(Y_j\mid\mathcal T\), with independent conditioning variables. Then
\[
 \begin{aligned}
 d_{j-1}+d_1
 &\ge d_j+d_{\rm cond},\\
 d_{\rm cond}
 &\ge d_1-\frac{3\eta}{2}
    \big(I(X_j;\mathcal S)+I(Y_j;\mathcal T)\big)
 =d_1-3\eta(G_j-G_{j-1}).
 \end{aligned}
\]
For the first line compare the independent vectors \((S_{j-1},X_j),(T_{j-1},Y_j)\) under addition. Their distance is \(d_{j-1}+d_1\) and bounds below \(d_j\) plus the mean distance of the last operands conditioned on the two totals separately. This follows by conditioning the vector difference on both totals instead of their difference. For the second line the objective in (7) is the distance minus \(3\eta/2\) times the sum of input entropies, plus linear terms. By (7) that mean distance is at least \(d_1-\tau(G_j-G_{j-1})\), since the lost input entropies are the entropy increments from \(j-1\) to \(j\). Sum over \(j\). For the second inequality the self-distances of both totals are at most \(2d_j\) by the triangle inequality. The sum--difference inequality bounds each doubling increment by twice its self-distance, giving even \(4d_j\). This is the entropy iteration of Raghavan \cite{Rag} on the newly selected mixed group.

To spell out the iteration, \(G_1=0\) and \(G_{2j}\le(1+18\eta)G_j+6d_1\). On the dyadic sequence this gives \(G_{2^l}\le6l d_1(1+18\eta)^l\). Both summand entropies are nondecreasing. Thus for \(\kappa=\log_2(1+18\eta)\), by dyadic iteration and monotonicity,
\[
 -\log(nq_t)\le H(S_t)-\log n\le C D t^\kappa\log(2t).
\]
Here collision entropy is at most Shannon entropy. We take \(\eta_0\) small enough that \(\kappa<1/8\). The atom cap and (2) give (3) as soon as
\begin{equation}
        s_*(t-1)\ge C_3 D\big(\eta^{-1}+t^\kappa\log(2t)\big). \tag{14}
\end{equation}
At \(\eta=\eta_0/L\) one may take \(t=\lceil C_4 D L^2\rceil\), because \(t^\kappa\) is bounded at this choice, \(1/s_*=O(L)\), and a sufficiently large absolute \(C_4\) absorbs all constants. At fixed \(\eta\) one can take \(t=\lceil C_4 D^2\rceil\). In particular (3) has no unknown additional time hypothesis at these times.

\begin{cor}\label{outside}
There is a translated \(2\)-proper symmetric convex coset progression of rank \(O(D)\) and parameter count at most \(ne^{O(DL)}\) containing at least \(ne^{-O(DL)}\) elements of \(A\).
\end{cor}
\begin{proof}
Take \(\eta=\eta_0/L\) and \(t=\lceil C_4 D L^2\rceil\). Then \(t^\kappa=O(1)\), \(\log(2t)=O(L)\) and (14) holds. The preceding entropy bound gives \(-\log(nq_t)=O(DL)\) as an upper estimate, so (3) and \(N(t)\ge N(1)\) give \(N(1)\le ne^{O(DL)}\). Use the capture at time one from Section 5, followed by Lemma~\ref{cut} below with \(s=2\). The properized progression is contained in the original image, so its parameter count is no larger than the original count. The estimate follows.
\end{proof}
The point of the corollary is the separate bound on the rank even when the size estimate loses a logarithmic factor.

\section{A uniform local central limit theorem}
\begin{theorem}\label{limit} For \(t\ge C_5D^2\), let \(\Sigma_X\) be the free covariance of \(X\) in the joint whitening. For \(z\in\Lambda,\ h\in T\), uniformly in both,
\begin{equation}
 \Pr(S_t-S_t'=(h,z))
 =\frac{\det\Lambda}{|T|(4\pi t)^{r/2}\sqrt{\det\Sigma_X}}
   \left[\exp\!\left(-\frac{z^\top\Sigma_X^{-1}z}{4t}\right)
                 +O\!\left(\frac{D^2}{t}\right)\right]. \tag{15}
\end{equation}
The error is additive inside the brackets. Determinants of rank zero are one. All constants are absolute. Here \(S_t'\) is an independent copy. One can exchange the two colours. In particular any fixed central ellipsoid of radius \(c\sqrt t\) is occupied at every torsion value for sufficiently large \(C_5\) depending on \(c\). Applying evaluation makes these actual signed sums of originals, with possible further identifications in the physical group.

\end{theorem}
\begin{proof} Applying the variance comparison of Section 3 to infinitesimal real frequencies gives \(cI\preceq\Sigma_X\preceq I\), and similarly for \(Y\). Every nonzero vector of \(\Lambda^*\) has norm at least a fixed positive constant. Otherwise the corresponding two integer-valued readings would each have variance smaller than an arbitrarily small absolute constant, hence by Chebyshev have a modal atom greater than \(1-\zeta\). Section 2 then forces both to be constant, contradicting generation. This argument also applies if one of the readings is already constant.

On a sufficiently small fixed real frequency ball, fourth moments from (11) and the cosine expansion for the independent difference give
\begin{equation}
                 \log u(\xi)=-4\pi^2 \xi^\top\Sigma_X\xi
                                           +O(\|\xi\|^4). \tag{16}
\end{equation}
Use the component trivial on \(T\). The ball is injective modulo the dual lattice. Outside this ball and on the other components, (1) gives \(u\le1-c s_*\) with an absolute constant, so the omitted integral is at most \(\|X\|_\infty e^{-c s_*(t-1)}\). On the ball \(u^t\le e^{-c' t\|\xi\|^2}\). Both bounds also hold with an arbitrary unit phase in Fourier inversion.

Here are details keeping the error independent of dimension in the leading coefficient. In variables \(y=\sqrt t\,\Sigma_X^{1/2}\xi\), put \(W=\|y\|^2\). The Gaussian integrand is \(e^{-4\pi^2 W}\). On the region \(W\le c_6\sqrt t\) the exponent error is \(O(W^2/t)\), bounded absolutely. Integration of the absolute error divided by the full Gaussian integral is \(O(r(r+2)/t)\), by the Gaussian fourth moment. On the complement, each of the Gaussian and the true integrand within the fixed ball is at most \(e^{-c'W}\). The normalized tail is at most \(\exp(Cr-c''\sqrt t)\) by reserving half the exponent and integrating the rest. The retained region lies inside the fixed ball for large \(C_5\). Increasing \(C_5\) makes that tail \(O(1/t)\), since \(r\le C_0 D\).

The outside-ball error is \(O(q_t/t)\). Compare the preceding exponential bound with the entropy lower bound on \(q_t\) from Section 6. For \(t\ge C_5 D^2\), \(t/L^{2/b}\) dominates \(D/\eta+D t^\kappa\log(2t)+\log t\) with any required constant by enlarging \(C_5\). At zero displacement the integral estimates first give \(q_t\) comparable to the main prefactor, absorbing the \(O(q_t/t)\) term. At arbitrary displacement use the same absolute-error estimates and the real Gaussian Fourier transform. The local Haar density in these coordinates is \(\det\Lambda/|T|\), proving (15). The rank-zero case follows directly from (1) on nontrivial characters and the same outside estimate.\end{proof}

\section{Collisions and relative entropy in the original group}\label{sec:physical}

In (15) the walk takes values in \(T\oplus\Lambda\). Let
\(\psi:T\oplus\Lambda\to G\) be evaluation and use
\(\phi=\psi|_\Lambda\), \(H_0=\psi(T)\) in Theorem B.
Our step is the image of \(X\) translated back by its original
anchor. In this section \(S_t\) denotes the sum of those steps
in \(G\). Its collision probability is
\[
        q_t^{\rm phys}=R_t(0)=\Pr(S_t=S_t')\ge q_t .
\]
The inequality can be strict even if the labels of the individual
steps are distinct. We compute the contribution of the kernel
using a comparison on the dual of \(G\).

\subsection{The Gaussian on an evaluation fibre}
For \(h\in H_0\) and \(z\in\Lambda\),
\begin{equation}\label{fold}
  \frac{e^{-\|z\|^2/t}}{V(t)}
    \le Q_t(h+\phi(z))
    =\frac{\sum_{\gamma\in\Gamma}e^{-\|z+\gamma\|^2/t}}
           {|H_0|\Theta_\Lambda(t)}
    \le\frac1{V(t)}=Q_t(0).
\end{equation}
Pair \(\gamma\) with \(-\gamma\) for the lower bound. For the
upper bound project \(z\) onto the span of \(\Gamma\), then use
shifted Gaussian maximality in that span. In particular a ball
of squared radius \(Bt\), evaluated and enlarged by \(H_0\),
has at most \(e^B V(t)\) distinct points.

The free part of the actual lifted difference has mean zero and
second moment at most \(2rt\). Evaluate the logarithm of
\eqref{fold} at this lift and take expectations. For all
positive integer times,
\begin{equation}\label{crossentropy}
 0\le D_{\rm KL}(R_t\Vert Q_t)-\log V(t)+H(R_t)\le 2r .
\end{equation}
At time one the atom bound in the lifting theorem and
\(\supp R_1\subseteq A-A\) give
\(\log n-O(D/\eta)\le H(R_1)\le\log n+2D\).
At later times, Cauchy--Schwarz on the two translated step-sum
laws gives \(\|R_t\|_\infty=q_t^{\rm phys}\).
Thus
\[
 -\log q_t^{\rm phys}\le H(R_t)\le\log V(t)+2r.
\]
In particular \(q_t^{\rm phys}\ge e^{-2r}/V(t)\) at every time.

\subsection{The upper collision bound}
Choose \(\eta>0\) sufficiently small depending on \(\epsilon\)
that \((1+\epsilon)(1-\kappa)>1\), where
\(\kappa=\log_2(1+18\eta)\) is as in Section 6. For the bounded
range of \(D\) where this choice is below \(\eta_0/L\), use
\(\eta_0/L\) and enlarge \(C_\epsilon\). Then for
\(t\ge C_\epsilon D^{1+\epsilon}\) the error term in (2) is
at most \(q_t/2\), by (14). Indeed \(s_*t\) dominates
\(D(\eta^{-1}+t^\kappa\log(2t))\) by any required constant.

For \(\chi\in\widehat G\) put \(u_\psi(\chi)=u(\chi\psi)\).
On \(1-u_\psi\le s_*\), (1) shows that \(\chi\) kills \(H_0\)
and gives a representative \(\xi\) of its free restriction
with \(\|\xi\|^2\le C(1-u_\psi)\). At any real temperature
\(v>0\) the reference transform is nonnegative. It is zero off
\(H_0^\perp\), and on this annihilator Poisson summation gives
\[
 \widehat Q_v(\chi)=
 \frac{\sum_{w\in\Lambda^*}e^{-\pi^2v\|\xi+w\|^2}}
      {\sum_{w\in\Lambda^*}e^{-\pi^2v\|w\|^2}}
 \ge e^{-\pi^2v\|\xi\|^2}.
\]
Here the last step again pairs opposite terms. Fix a sufficiently
small absolute \(\alpha>0\). On the good set this proves
\(u_\psi^t\le\widehat Q_{\alpha t}\).
Off that set the integral of \(u_\psi^t\) is at most
\(\|X\|_\infty e^{-s_*(t-1)}\), since evaluation on the first
support is injective. Consequently
\[
 q_t^{\rm phys}=\int_{\widehat G}u_\psi^t
 \le Q_{\alpha t}(0)+q_t/2
 \le \frac{\alpha^{-r/2}}{V(t)}+\frac{q_t^{\rm phys}}2 .
\]
For the second inequality use monotonicity of \(\Theta_\Gamma\)
and Poisson scaling on \(\Lambda\). Absorb the last term and
use \eqref{crossentropy}. This proves both long-time estimates
of Theorem B. For \(0<\epsilon<1\) this comparison begins at
a smaller order in \(D\) than the local estimate (15).

The same calculation shows that independent Gaussian noise at
the matching temperature preserves the collision up to the
same factors. On the good set,
\(\widehat Q_t\ge e^{-Ct(1-u_\psi)}\ge u_\psi^{Ct}\).
Integrating \(u_\psi^t\widehat Q_t^2\) there gives at least half
of \(q_{\lceil(1+2C)t\rceil}^{\rm phys}\) by the preceding
error estimate at that time. By Gaussian scaling, for independent
\(Z_t\) with law \(Q_t\),
\[
 e^{-O_\epsilon(D)}q_t^{\rm phys}
 \le \|\cL(S_t+Z_t)\|_2^2\le q_t^{\rm phys}.
\]

\subsection{The free expansion rate}
We next show that the coefficient of \(\log t\) in the free
heat sum is \(r/2\) up to an additive error \(O(r)\) in the
logarithm, uniformly down to time one. The point is to control
every section of the dual lattice in its own dimension.

\begin{lemma}\label{dualroot}
Every nonzero sublattice \(B\le\Lambda^*\) of rank \(k\)
has \(\det B\ge c^k\) for an absolute \(c>0\).
\end{lemma}
\begin{proof}
For \(r>0\) choose a sublattice of minimum determinant root
\(\delta=(\det B)^{1/k}\). Existence follows by exterior
discreteness at each rank. Saturation makes \(B\) primitive.
In its span \(W\) the projection of \(\Lambda\) is \(B^*\).
The lattice \(\delta^{-1}B\) has determinant one and every
sublattice has determinant at least one. Its dual \(\delta B^*\)
has the same property by the complementary determinant identity
for primitive sections, obtained by extending a lattice basis.

Project both laws to \(W\) and reduce modulo \(2B^*\).
The two sets of differences generate this binary space of
dimension \(k\). The binary argument of Section 2 applies
starting on this quotient, because (10) holds on all further
quotients. At each stage the log order removed is at most twice
the current mean input entropy, and the next mean entropy is at
most half the current one. Thus \(k\log2\) is at most four times
the starting mean entropy.

On the other hand each projected law before reduction has
centered second moment at most \(k\). Compare it with weights
\(e^{-\pi\delta^2\|z-\E z\|^2/s^2}\) on \(B^*\).
Its entropy, hence also the entropy after reduction, is at most
\[
  \pi\delta^2 k/s^2+\log\rho_s(\delta B^*)
   \le \pi\delta^2 k/s^2-k\log(1-e^{-1/(2e s^2)}),
\]
where \(\rho_s(M)=\sum_{x\in M}e^{-\pi\|x\|^2/s^2}\).
The first bound uses shifted maximality. The second is the
heat trace estimate of Letwin, Reis and Rothvoss
\cite[Section 4, final proof]{LRR}. Choose \(s>0\) small
absolutely so the second term is below \(k\log2/8\).
The first term must then be at least \(k\log2/8\), which
bounds \(\delta\) from below.
\end{proof}

Apply the same heat trace estimate to \(c^{-1}\Lambda^*\)
using Lemma~\ref{dualroot}. This gives
\(\log\rho_{1/\sqrt\pi}(\Lambda^*)=O(r)\). Poisson summation
now yields, for \(t\ge1\),
\[
 \log\frac{\Theta_\Lambda(t)}{\Theta_\Lambda(1)}
 =\frac r2\log t+
 \log\frac{\rho_{1/\sqrt{\pi t}}(\Lambda^*)}
          {\rho_{1/\sqrt\pi}(\Lambda^*)}
 =\frac r2\log t+O(r).
\]
The rank-zero formula holds with both free sums equal to one.
Substituting in \(V(t)/V(1)\), and applying \eqref{crossentropy}
at time one, gives
\begin{equation}\label{physicalbill}
 \log\frac{V(1)}n
 =-\log(nq_t^{\rm phys})-\frac r2\log t+
   \log\frac{\Theta_\Gamma(t)}{\Theta_\Gamma(1)}
     +O_\epsilon(D).
\end{equation}
This completes the proof of Theorem B.

\subsection{A covering criterion at time one}
The time-one Gaussian predicts the original differences with
mean score
\[
 \frac1n\sum_{a,b\in A} Q_1(a-b)
          =\frac n{V(1)}e^{O_\epsilon(D)} .
\]
For the upper bound use the peak. For the lower bound take the
first-colour sites in a ball of squared radius \(2r\) about the
free mean. By the trace and atom bounds these include
\(ne^{-O_\epsilon(D)}\) distinct original sites, with pair
differences of squared norm at most \(8r\) in the lift. Apply
\eqref{fold} on those pairs.

\begin{cor}\label{physicalcover}
Fix \(\epsilon>0\) and \(B>0\). If the law of Theorem B satisfies
\(D_{\rm KL}(R_1\Vert Q_1)\le BD\), then \(A\) is covered by
\(e^{O_{\epsilon,B}(D)}\) translates of one \(2\)-proper symmetric
convex coset progression of rank \(O(D)\) and doubled parameter
count at most \(n\).
\end{cor}
\begin{proof}
We have \(V(1)\le ne^{O_{\epsilon,B}(D)}\).
Recenter the preceding ball at one occupied site. The image
of the radius-\(\sqrt{8r}\) ball, including \(H_0\), has at
most \(e^{8r}V(1)\) points by \eqref{fold}. One translate
contains the indicated original sites. Use Lemma~\ref{cut}
with \(s=4\) and with just these contacts as its target subset.
This keeps \(ne^{-O_{\epsilon,B}(D)}\) contacts in a translate
of a four-proper progression inside that image. Its parameter
count equals its cardinality. The size adjustment in Section 5
now gives the stated doubled budget and cover.
\end{proof}

For the selection of Sections 1--4 with fixed penalty, Theorem C
shows that the right side of \eqref{physicalbill} can exceed any
fixed multiple of \(D\) simultaneously at all eligible times.
The internal progression in Theorem A uses the long walk directly.

\section{An internal progression at near-linear depth}
\begin{lemma}\label{cut}
For \(C\) symmetric convex in a rank-\(r\) lattice, let \(P_0=H_0+\phi(C\cap\Lambda)\). For a nonempty \(S\subset P_0\) there is an \(s\)-proper progression of rank at most \(r+1\) inside \(P_0\) having a translate that captures at least \(e^{-O_s(r+1)}|S|\) points of \(S\).
\end{lemma}
\begin{proof}
A maximal packing by translates of \(C/8\) at lattice sites of \(C\) covers the sites by at most \(9^r\) lattice translates of \(U=C/4\) upon doubling the packing body. Retain the best cell and translate it back. Put \(N=\ker(\Lambda\to G/H_0)\), \(a=|N\cap U|\), \(b=|N\cap8sU|\). The same packing bound in the span of \(N\) gives \(b\le(16s+1)^r a\).
Set \(\delta=1/(8sb)\). Choose a real linear functional \(\ell\) whose value on every nonzero \(x\in N\cap8sU\) has distance greater than \(2s\delta\) from \(\Z\). Independent uniform values modulo one on a lattice basis give this by a union bound, since the nonzero integer multiple of a uniform phase is uniform.

For each retained physical point choose one representative modulo \(H_0\) in \(U\), then add \(N\cap U\) to obtain \(a\) representatives in \(2U\). Their phases are separated by more than \(2s\delta\). A random interval of length \(\delta\) therefore meets one of these phases with probability \(a\delta\). Fix an interval with at least the mean number of hits. Differences of the hits belong to the image of
\[
 \{(x,j):x\in4U,\ |\ell(x)-j|\le\delta\}
 \quad\text{on }\Lambda\times\Z,\qquad(x,j)\longmapsto\phi(x),
\]
with \(H_0\) included. On the \(s\)-dilate a collision forces the difference of the first coordinates into \(N\cap8sU\) with phase norm at most \(2s\delta\). Thus those coordinates agree, then the integer coordinates agree, and finally the period entries agree. Since \(4U=C\), the progression lies in \(P_0\). Subtracting one hit gives the claimed capture.
\end{proof}

\begin{proof}[Proof of Theorem A]
\emph{A spectral second moment.}  Take \(\eta\) a sufficiently small fixed constant depending on \(\epsilon\), so that \((1+\epsilon)(1-\kappa)>1\). For bounded \(D\) below the threshold where \(\eta\ge\eta_0/L\), one may use \(\eta_0/L\) and increase the constant in \(m\). Then \(m=\lceil C_\epsilon D^{1+\epsilon}\rceil\) satisfies (14), with room to make the outside mass at most \(q_m/16\) by increasing the constant. Condition the Haar density \(u^m/q_m\) on the good characters in (1). For their minimum-norm lifts the second moment matrix \(B\) has \(\operatorname{tr} B\le C s_*\). Decrease the constant in \(s_*\) in advance so this trace is as small as needed, and increase \(C_\epsilon\) accordingly. Intersect
\[
                z^\top Bz\le 1/(32\pi^2),\qquad \|z\|^2\le 16r
\]
with \(\Lambda\) and take all \(T\)-coordinates. For any one of these sites, the conditional average real part of its character is at least \(1-2\pi^2 z^\top Bz\ge15/16\). Even allowing the omitted characters to contribute \(-1\), the actual probability of this displacement in \(S_m-S'_m\) exceeds \(q_m/2\). Thus each site evaluates into \(m(A-A)\).

The selected \(X-X'\) has free covariance \(2\Sigma_X\preceq2I\). By Markov the two displayed tests hold together with probability at least \(1/2\), using the small trace, with the rank-zero convention understood. Fixing an actual second operand therefore gives at least \(1/(2\|X\|_\infty)\) distinct physical first operands in one translate. This selection uses their actual differences, so the possible folding of other parameters cannot lower this count. This proves the untrimmed claim for a possibly anisotropic body.

\emph{The entire ball in the same normalization.} One can dispense with the quadratic cut by \(B\). On a fixed ball of small radius \(c_7\) about zero in the trivial torsion component, \(u(\xi)>1/2\) and
\[
                          \nabla^2\log u\preceq-c_8 I.
\]
Indeed \(u\) is the transform of the actual difference. Its negative directional second derivative at zero is \(8\pi^2\) times the directional variance of \(X\), bounded below on unit directions. For a unit direction \(v\) the change is bounded by \(C\E[\langle v,X-X^\prime\rangle^2\langle \xi,X-X^\prime\rangle^2]\), which is \(O(\|\xi\|^2)\) by the cosine bound and the uniform fourth moments in Section 7. The log Hessian subtracts a positive semidefinite term. Use the same injective radius as in Section 7. Outside this ball (1) bounds \(u\) by \(1-cs_*\). Hence the omitted relative mass under \(u^m\) is at most \(1/16\), after choosing \(C_\epsilon\) large.

On the ball the probability proportional to \(u^m\) has covariance \(\preceq (c_8m)^{-1}I\). For completeness, on any unit line the marginal density has form \(e^{-c_8m x^2/2}g(x)\) with \(g\) even log-concave. This follows by integrating the jointly log-concave function obtained by removing the one-dimensional Gaussian factor, including the convex ball indicator, and applying Pr\'ekopa's marginal theorem. Thus \(g\) decreases in \(|x|\), and integrating the increasing function \(x^2\) against this extra weight only decreases the Gaussian second moment by the opposite-monotonicity covariance inequality. Symmetry gives mean zero. The same inversion now works on \emph{every}
\[
                         (h,z)\in T\times(\Lambda\cap B_{c_9\sqrt m})
\]
with \(c_9>0\) absolute and small. In particular it works for \(\|z\|\le4\sqrt r\) on increasing \(C_\epsilon\). Every such site has probability at least \(q_m/2\). At the larger radius the argument holds for every integer \(m\) satisfying (14) with sufficiently large constant. The choice \(m=O(DL^2)\) is available if \(\eta=\eta_0/L\), with the corresponding weaker capture bound.

\emph{Properness and size cut.} Denote the physical ball image at radius \(4\sqrt r\) by \(P_0\) and the image of \(T\) by \(H_0\). The cardinality of \(P_0\) is at least \(ne^{-O_\epsilon(D)}\) by the actual anchored pairs. If \(|H_0|\le n\), halve the radius until the physical image first has at most \(n\) points, or keep it as is if already within budget. Each step costs at most \(5^r\) on physical cardinality. A maximal subset of the original parameter ball separated by more than half its radius has at most \(5^r\) elements by volume packing, and their half-radius translates cover the lattice sites. Apply Lemma~\ref{cut} to the resulting image with all its points as targets. It retains \(e^{-O_s(r+1)}\) of its distinct size with rank at most \(r+1\), proper on the prescribed dilation. In the case \(|H_0|>n\), choose consecutive subgroups \(J<J'\) of prime index bracketing \(n\), with \(|J|\le n<|J'|\). A lift of a quotient generator and the symmetric integer interval of radius \(\lfloor(n/|J|-1)/(4s)\rfloor\) give the desired \(s\)-proper subgroup progression in \(H_0\), of size between \(c_s n\) and \(n\). When the interval radius is zero simply use \(J\). This gives the first assertion.

Finally cover the parameters of the uncut ball by \(e^{O(r)}\) lattice translates of a ball of half the radius. In the cell containing the most original contacts, apply Lemma~\ref{cut} with properness factor \(2s\). A translate of the resulting progression \(P'\) contains a subset \(B\subseteq A\) of size at least \(ne^{-O_{\epsilon,s}(D)}\). Its doubled body is \(s\)-proper and still contained in the original ball image, since the lemma uses at most the half-radius body in its original coordinates. Maximal disjoint translates of \(B\) by points of \(A\) number at most \(Kn/|B|\), and the centres plus \(B-B\) cover \(A\). The doubled body contains \(B-B\), proving the second assertion.
\end{proof}

\section{The period forced by mixed differences}\label{sec:period}

In this section \(p\) denotes a prime. Multiplication by \(p\)
kills every element of \(G=\F_p^m\) and retains the entire free
coordinate of a label. We use this distinction to estimate the
dimension of the subgroup \(H_0\) in Theorem C.

\subsection{A bound for the codimension of the period}

Let \(X,Y\) be independent words in \(G\). Give their supports
labels \(f(x),g(y)\) in \(T\oplus\Lambda\), with \(T\) finite
and \(\Lambda\) a lattice. Assume \(f(x)-g(y)\) is determined
by \(x-y\) and a homomorphism \(\psi:T\oplus\Lambda\to G\)
recovers the two words up to separate translations.
Put \(H_0=\psi(T)\).

\begin{lemma}\label{periodcost}
Let \(M=\prod_i M_i\) and \(N=\prod_i N_i\) be product laws
on \(G\). Suppose every letter has probability at least
\(\alpha>0\) under every \(M_i,N_i\). Then
\[
 \alpha^2\operatorname{codim}_G(H_0)\log p
 \le (p+1)\big(D_{\rm KL}(X\Vert M)+D_{\rm KL}(Y\Vert N)\big).
\]
\end{lemma}
\begin{proof}
First suppose the words are fixed outside a set \(J\) of
positions, with possibly different fixed letters in each colour.
Put \(b_X=|J|\log p-H(X)\) and define \(b_Y\) likewise.
Write \(k_J\) for the dimension spanned by the axes in \(J\)
modulo \(H_0\).

Take independent copies \(Y_1,\ldots,Y_p\) independent of
one common \(X\). The observations \(Z_i=X-Y_i\) determine
\[
 W=p f(X)-B,\qquad B=\sum_{i=1}^p g(Y_i).
\]
By conditional independence given \(X\) and
\(H(Z_i)\le |J|\log p\),
\[
 H(W)-H(B)=I(X;W)\le\sum_i I(X;Z_i)\le p b_Y.
\]
There can be several values of \(B\) above the same evaluated
sum. To bound its full entropy, introduce an independent copy
\(X'\) of \(X\). We have
\[
 \begin{aligned}
 H(B)&\le H(-f(X')+B)\\
 &\le H(X)+\sum_i\big(H(g(Y_i)-f(X'))-H(X)\big)
 \le H(X)+p b_X .
 \end{aligned}
\]
Indeed each entropy increment is the mutual information of
the new summand with the new total. It can only decrease when
earlier independent summands are added to the initial noise
\(-f(X')\). Evaluation makes the labels injective, and the
mixed difference has the same entropy in both groups.

Now \(\psi(W)=-\psi(B)\) has entropy at least \(H(Y)\).
Given \(\psi(B)\), the variable \(p f(X)\) is still independent
of \(B\) and has its original law. Hence
\[
 H(Y)+H(p f(X))\le H(W)\le H(X)+p(b_X+b_Y).
\]
From \(p f(X)\) we recover the free label and therefore
\(X\bmod H_0\), since multiplication by \(p\) is injective on
\(\Lambda\). Each fibre of this quotient on the varying
coordinates has at most \(p^{|J|-k_J}\) points. It follows that
\(H(p f(X))\ge k_J\log p-b_X\), giving
\begin{equation}\label{periodaxes}
             k_J\log p\le p b_X+(p+1)b_Y .
\end{equation}

For general words, mark each letter \(x\) in the first word
at position \(i\) with probability \(\alpha/M_i(x)\) and each
letter \(y\) in the second with probability \(\alpha/N_i(y)\).
Use independent coins. Reveal the two lists of marks and the
letters of both words outside the set \(J\) of doubly marked
positions. Call this record \(C\). Conditional on a record the
two words remain independent, since the mark lists are specified
separately and the revealed positions are then fixed. Under
\(M\otimes N\) all unrevealed letters are independent uniform,
since each letter has joint probability \(\alpha\) with its mark.
Apply the relative entropy chain rule to the words and their
record, using the same marking rule for both pairs of laws. Thus
\[
 \E\big(b_X(C)+b_Y(C)\big)
 \le D_{\rm KL}(X\Vert M)+D_{\rm KL}(Y\Vert N),
\]
where the two deficits use the conditional laws and \(J=J(C)\).
Choose coordinate axes giving a basis modulo \(H_0\). Each
belongs to \(J\) with probability at least \(\alpha^2\).
Averaging \eqref{periodaxes} proves the lemma.
\end{proof}

\subsection{A minimization on the alphabet}

Fix \(0<\eta\le\eta_0\), taking \(\eta_0\le1/10\). Write
\(w=\lfloor\sqrt p\rfloor\) and use \(|x|_p\) for the least
absolute residue. On \(\F_p\) put
\[
 \gamma(x)=Z^{-1}e^{-|x|_p^2/w^2},\qquad
 \Phi(P,Q)=d(P,Q)+\tfrac\eta2
          \big(D_{\rm KL}(P\Vert\gamma)+D_{\rm KL}(Q\Vert\gamma)\big).
\]
Thus \(\Phi\) is \(F\) of Section 1 plus the linear term
\(\tfrac\eta2(\E_P+\E_Q)(-\log\gamma)\). Let \(u\) be its
minimum on pairs of probability laws on the alphabet.

\begin{lemma}\label{fullletters}
For all sufficiently large \(p\) in terms of \(\eta\), every
minimizer has full support in each colour. For either marginal
\(P\) we have
\[
 \|P\|_\infty\le 1/50,\qquad
 \E_P |x|_p^2\le C_\eta w^2,\qquad H(P)\ge\log w-O_\eta(1).
\]
\end{lemma}
\begin{proof}
For the uniform \(U\) on \([-w,w]\) put \(l=2w+1\).
The difference has its ordinary triangular distribution, so
\[
 d(U,U)=\frac{2}{l}\sum_{i=1}^{l-1}-(i/l)\log(i/l)\le\tfrac12
\]
by the trapezoidal bound for a concave function.
Since \(Z\le1+\sqrt\pi w\le l\) by integral comparison,
\(D_{\rm KL}(U\Vert\gamma)\le(w+1)/(3w)\). Thus \(u\le0.56\).
At a minimum \(d(P,Q)\le0.56\) and each divergence is at most
\(1.12/\eta\). Testing an atom of mass \(b\) gives a lower
bound \(b\log Z-\log2\) for its marginal divergence. As
\(Z\asymp w\), this proves the atom bound. Test
\(|x|_p^2/(2w^2)\) in the variational formula for divergence
to obtain the moment bound, since the exponential moment under
\(\gamma\) is bounded by an absolute constant. Expanding the
divergence gives the entropy bound.

Let \(X,Y\) have the minimizing laws \(P,Q\). Interchange
colours so that \(I(X;X-Y)\le d(P,Q)\), the mean of the two
input mutual informations with the difference. Given \(X-Y=z\),
the first input belongs to \(z+\supp Q\). Testing that set
in conditional relative entropy and using Jensen gives
\[
 \Pr(Y+X'-X\in\supp Q)
 =\E_z P(z+\supp Q)\ge e^{-I(X;X-Y)}\ge e^{-0.56},
\]
where \(X'\) is an independent copy. Since
\(\Pr(X'=X)\le1/50\), some \(h\ne0\) satisfies
\(\Pr(Y-h\in\supp Q)>1/2\).
If \(\supp P\) is proper, translation by \(h\) takes some
\(x_0\) in it outside, since \(p\) is prime. The law of
\(x_0+h-Y\) then has mass \(b<1/2\) outside \(\supp(P-Q)\).
Replacing \(P\) by \((1-t)P+t\delta_{x_0+h}\) changes \(\Phi\) by
\[
                   (b-a_0)t\log(1/t)+O(t),
                   \qquad a_0=(1+\eta)/2 .
\]
Only newly occupied atoms contribute to the displayed coefficient.
This contradicts minimality for small \(t>0\). Once \(P\) has
full support, the difference does too, and adding any missing
letter to \(Q\) gives the same contradiction with \(b=0\).
\end{proof}

\subsection{Choosing the letter counts}

Among minimizing pairs choose \(P_*,Q_*\) maximizing the squared
Euclidean norm of their average \(s=(P_*+Q_*)/2\). For even
\(m\) round each law to a probability vector with denominator
\(m/2\), taking floors of the counts and distributing the
remainder to the largest fractional parts. Denote the rounded
laws by \(P^{(m)},Q^{(m)}\), with average \(s_m\). Our set is
the type class
\[
 A=\{x\in\F_p^m:\ \#\{i:x_i=z\}=m s_m(z)
                      \text{ for every }z\in\F_p\}.
\]
In the following limits \(p,\eta\) are fixed.

\begin{prop}\label{typeproduct}
If independent words \(X,Y\) on \(A\) satisfy
\(F(X,Y)\le\min_A F+o(m)\), then every labelling as in
Lemma~\ref{periodcost} has \(\operatorname{codim}_G H_0=o(m)\).
Here \(\min_A F\) denotes the minimum over pairs of laws on \(A\).
\end{prop}
\begin{proof}
Add to \(F\) the sum of the single-letter linear terms in
\(\Phi\), obtaining \(\Phi_m\). The addition is constant on
pairs of laws on \(A\). Let \(P_i,Q_i\) be the random conditional
laws of the letters given their respective pasts. Conditioning
the next difference on both pasts instead of their difference
gives
\[
       \Phi_m(X,Y)\ge\sum_{i=1}^m\E\Phi(P_i,Q_i)\ge m u.
\]
Conversely take the first word uniform on the product of the
two half-length type classes of \(P^{(m)},Q^{(m)}\), and the
independent second word with the halves interchanged.
By multinomial counting, each input entropy differs from the
sum of its letter entropies by \(O_p(\log(m+1))\).
The output entropy is bounded above by the sum of its letter
entropies. Symmetry and continuity give
\[
 \min_A\Phi_m\le m\Phi(P^{(m)},Q^{(m)})+O_p(\log(m+1))
              =m u+o(m).
\]
Thus the mean scalar excess for the proposed pair is \(o(1)\).

Choose an independent uniform index \(I\) and let
\(S=(P_I+Q_I)/2\). Then \(\E S=s_m\).
For every \(\delta>0\), pairs whose average has squared norm
at least \(\|s\|^2+\delta\) have excess bounded away from zero
by compactness and the maximizing choice of \(s\).
Hence \(\E\|S\|^2\le\|s\|^2+o(1)\), so
\(\E\|S-s\|^2=o(1)\). Given \(I=i\) the two pasts are
independent. Taking the trace of the conditional covariance gives
\[
 \frac1m\sum_i
 \big(\E\|P_i-\E P_i\|^2+\E\|Q_i-\E Q_i\|^2\big)
 \le 4\E\|S-s\|^2=o(1).
\]
This is where maximizing the norm of the average allows us to
use the same type for both words without a uniqueness assumption.

For each \(i\) choose a scalar minimizing pair \(M_i,N_i\)
nearest to \((\E P_i,\E Q_i)\). By compactness the mean squared
distance of \((P_i,Q_i)\) from the minimizing set is \(o(1)\),
since its mean excess is \(o(1)\). The last display and the
triangle inequality give mean squared distance \(o(1)\) to the
chosen pairs. By Lemma~\ref{fullletters} and compactness all
their letter probabilities have a common lower bound
\(\alpha_{p,\eta}>0\). The bound
\(D_{\rm KL}(P\Vert M_i)\le\|P-M_i\|^2/\alpha_{p,\eta}\)
follows from \(\log t\le t-1\). The chain rule now gives
\[
 \begin{aligned}
 &D_{\rm KL}(X\Vert\textstyle\prod_i M_i)
    +D_{\rm KL}(Y\Vert\textstyle\prod_i N_i)\\
 &\qquad=\sum_i\E\big(D_{\rm KL}(P_i\Vert M_i)
                       +D_{\rm KL}(Q_i\Vert N_i)\big)=o(m).
 \end{aligned}
\]
Apply Lemma~\ref{periodcost} at the fixed prime.
\end{proof}

\subsection{The cost of uniform noise}

\begin{proof}[Proof of Theorem C]
Lemma~\ref{fullletters} and concavity give \(H(s)\ge\log w-O_\eta(1)\).
The reverse bound follows by comparison with \(\gamma\).
Multinomial counting gives \(\log n=m H(s)+o(m)\).
Every word of our type satisfies
\[
               \sum_i |x_i|_p^2\le C_\eta m w^2.
\]
Every sum of two words obeys the same bound with four times
the constant. Summing the weights of \(\gamma^{\otimes m}\)
gives \(|A+A|\le e^{4C_\eta m}Z^m\) and \(D=O_\eta(m)\).

For the lower bound let \(U,V\) be independent samples from
\(s\), using centred integer representatives. Let \(l,h\) be
the first points where the cumulative mass reaches \(1/4,3/4\),
respectively. Given \(U\le l\), the event \(U+V\le l+h\)
has probability at least \(3/4\). Given \(U\ge h\), it has
probability at most \(1/4+1/50\) by the atom bound. Both
conditioning events have mass at least \(1/4\). The binary
divergence bound \(D_{\rm KL}(b\Vert c)\ge 2(b-c)^2\) gives
\(I(U;U+V)\gg1\). Reduction modulo \(p\) loses at most the
entropy of the carry in \(\{-1,0,1\}\), whose nonzero probability
is \(O_\eta(w^2/p^2)\) by the moment bound. Thus
\(H(s*s)-H(s)\gg1\) for large \(p\), with convolution in \(\F_p\).
For two independent uniform words of type \(s_m\), each joint
letter count has variance \(O(m)\) by sampling without replacement.
Hence there are pairs with joint frequencies tending to \(s\otimes s\).
Simultaneously permuting their positions puts a whole type with
frequencies tending to \(s*s\) in \(A+A\). Counting this type
gives \(D\gg m\).

The initial pair in Section 1 minimizes \(F\). At every
subsequent choice in Section 4, the restrictions of that pair
to the surviving sets, renormalized, have objective in (7) at
most \(\min_A F+O(\delta)\) by (4)--(6). The penalties in (7)
are nonnegative. Thus Proposition~\ref{typeproduct} applies to
every resulting pair, since the labels preserve mixed differences.
This proves \(\dim H_0=m-o(m)\).

Form the difference of the two independent \(t\)-step walks
on the centred integer representatives of the first colour.
Independence and cancellation of the means bound its expected
squared norm by \(2C_\eta t m w^2\). Compare its entropy with
weights \(e^{-\|x\|^2/(tw^2)}\) on \(\Z^m\), whose sum is at most
\((1+\sqrt{\pi t}\,w)^m\). Reduction gives
\[
                   H(R_t)\le m\log(w\sqrt t)+O_\eta(m).
\]
Every \(H_0\)-invariant probability has peak at most
\(p^{-m+o(m)}\). Subtracting the entropy bound from \(\log|H_0|\)
proves the stated lower bound, uniformly in \(t\).

\emph{Restricting the type before minimization.}
Call a letter exceptional when \(|x|_p>p/8\). The number \(j\)
of such letters is fixed by the type and \(j/m=O_\eta(1/p)\).
Fix their positions and values in any feasible pattern, giving
\(A'\). Each word of \(A\) can be sent into \(A'\) by permuting
at most \(2j\) positions. Match the old exceptional positions
to the prescribed ones by value and complete the permutation on
their union. The additive errors belong to a Hamming ball \(E\)
with
\[
 \log |E|\le m h_2(2j/m)+2j\log p=O_\eta(m(\log p)/p),
\]
where \(h_2\) is binary entropy in nats. Thus \(A\subset A'+E\),
so \(n\le |A'||E|\) and \(|A+A|\le |A'+A'||E|^2\).
Consequently \(D'=1+\log(|A'+A'|/|A'|)\asymp_\eta m\).
Applying the map to both words of a minimizing pair drops
each input entropy by at most \(\log|E|\) and increases the
difference entropy by at most \(2\log|E|\). Hence
\[
             0\le \min_{A'} F-\min_A F\le (2+2a_0)\log|E|.
\]

For \(x\in A'\) write \(\tilde x\in\Z^m\) for its centred
representative. Differences vanish on exceptional positions
and have absolute value at most \(p/4\) elsewhere. Every mixed
difference equality on surviving sets therefore holds over
\(\Z^m\). Sending the generators in Section 4 to these integer
vectors minus their respective anchors gives a homomorphism
on the presentation. Restrict it to the final subgroup. Its
reduction modulo \(p\) is the original evaluation, so \(H'_0=0\).

Let \(B\) denote the real linear extension of the integer map
on the free lattice. For the selected words on \(A'\) joint
covariance normalization gives
\[
 \tr(BB^\top)=\tr\Cov(\tilde X)+\tr\Cov(\tilde Y)
              \le 2C_\eta m w^2 .
\]
The lattice Gaussian \(Z_1\) of weights \(e^{-\|z\|^2}\)
has covariance at most \(I/2\), by completing the square and
using shifted maximality in its moment generating function.
The expected squared norm of \(B Z_1\) is therefore at most
\(C_\eta m w^2\). The same integer entropy comparison gives
\[
 \log V'(1)\le H(Q'_1)\le H(B Z_1)\le m\log w+O_\eta(m).
\]
The first inequality uses the peak in \eqref{fold}.
As \(\log|A'|\ge m\log w-O_\eta(m)\), the atom bound and
\eqref{crossentropy} give \(D_{\rm KL}(R'_1\Vert Q'_1)=O_\eta(m)\).
\end{proof}

The sets in Theorem C also admit a direct cover. Put
\(b=\lfloor(n^{1/m}-1)/4\rfloor\). For large \(p\) we have
\(b\asymp_\eta w\) and \(4b+1<p\). The cube \([-b,b]^m\)
is proper on its double modulo \(p\), with \((4b+1)^m\le n\)
doubled parameters. Round each centred coordinate to a nearest
multiple of \(2b+1\). By Cauchy--Schwarz and the second moment
bound, the vector of multipliers has \(\ell^1\) norm \(O_\eta(m)\).
Summing \(e^{-\|z\|_1}\) on \(\Z^m\) bounds the number of such
centres by \(e^{O_\eta(m)}\). Thus the original set already
has the covering conclusion of Corollary~\ref{physicalcover}.
The obstruction concerns the choice of period before the
coordinate restriction.

\end{document}